\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{xcolor,pict2e,caption,titlesec}
\definecolor{deep}{HTML}{205865}
\definecolor{ink}{HTML}{202629}
\definecolor{warm}{HTML}{994816}
\definecolor{ruleline}{HTML}{A6B2B4}
\titleformat{\section}{\large\sffamily\bfseries}{\color{deep}\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries}{\color{deep}\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .5ex minus .4ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .4ex}{.7ex}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Proper-cluster spectroscopy and the static detection threshold for opposite thermal chirality},pdfauthor={Mark Gladden - GPT-6 Astra}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\SU}{\mathrm{SU}}

\newcommand{\hc}{\mathrm{h.c.}}

\newcommand{\id}{\mathbf 1}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\allowdisplaybreaks[1]
\title{Proper-cluster spectroscopy and the static detection threshold for opposite thermal chirality}
\author{Mark Gladden - GPT-6 Astra\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\begin{center}
{\sffamily\bfseries\LARGE Proper-cluster spectroscopy and the static detection threshold for opposite thermal chirality\par}
\vspace{8pt}{\large Mark Gladden - GPT-6 Astra}\par
\vspace{2pt}{\small EQP.ai research laboratory}
\end{center}
\begin{abstract}
Can bulk pair spectroscopy distinguish the two chiralities of a paired three-fermion composite? We construct square-lattice systems with opposite chiral central charges and identical two-time spectra for every pure proper on-site cluster. With an odd number \(q\geq3\) of microscopic flavors, the probes include every pure annihilation product of orders \(1\) through \(q-1\), their adjoints, and all cross correlations. Equality holds at the same momentum and frequency in finite-volume Gibbs states, in the unique ground states and in paired bulk limits. It persists in a relatively open family preserving translation, flavor symmetry, fermion parity, compensated inversion and the conjugate pairing of the Hamiltonians. At the constrained point a different statement holds for arbitrary spatial supports: equal-time polynomials of total elementary degree below \(2q\) have identical ground-state expectations, while a degree-\(2q\) bond quadrature distinguishes the two signs. The microscopic model has high-body interactions and an explicit charge-\(2q\) pairing source. The static threshold is not asserted under general perturbations.
\end{abstract}

\section{What information does a pair spectrum add?}
An on-site pair can be injected at one site and removed at another. Its susceptibility is a four-field measurement, but the fields occur in two packets, not at four independently specified space-time points. For three flavors there are three such elementary pair channels. Suppose all their complex response amplitudes, the single-fermion responses, and all the anomalous and cross-channel amplitudes are available. Even this input can be exactly the same for two bulk systems with different chiral central charges. In the example below an operator on one bond does distinguish the signs. It contains six elementary fields, and at equal time no polynomial of lower degree can do so.

Two restrictions do different jobs here. For dynamics, each insertion transforms in a single exterior power of the flavor representation. The time between insertions and the distance between their sites are unrestricted. For the static result the insertions need not be clustered at all. The cost of changing an encoded occupation at two distinct sites, rather than a representation-theoretic degeneracy of response functions, sets the threshold. Figure~\ref{fig:geometry} shows the distinction.
\begin{figure}[htbp]
\centering
\begingroup\sffamily\setlength{\unitlength}{1pt}%
\begin{picture}(448,98)%
\put(2,90){\makebox(0,0)[l]{{\color{deep}\bfseries\footnotesize A. Two-time on-site spectroscopy}}}%
\put(234,90){\makebox(0,0)[l]{{\color{deep}\bfseries\footnotesize B. Equal-time elementary degree}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(218,7)(218,96)}%
{\color{ruleline}\linethickness{0.6pt}\Line(14,53)(59,53)}%
{\color{ruleline}\linethickness{0.6pt}\Line(59,53)(59,74)}%
{\color{ruleline}\linethickness{0.6pt}\Line(59,74)(14,74)}%
{\color{ruleline}\linethickness{0.6pt}\Line(14,74)(14,53)}%
{\color{deep}\put(29,63){\circle*{6.6}}}%
{\color{deep}\put(44,63){\circle*{6.6}}}%
\put(36.5,45){\makebox(0,0)[c]{{\footnotesize $(r,t)$}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(135,53)(180,53)}%
{\color{ruleline}\linethickness{0.6pt}\Line(180,53)(180,74)}%
{\color{ruleline}\linethickness{0.6pt}\Line(180,74)(135,74)}%
{\color{ruleline}\linethickness{0.6pt}\Line(135,74)(135,53)}%
{\color{deep}\put(150,63){\circle*{6.6}}}%
{\color{deep}\put(165,63){\circle*{6.6}}}%
\put(157.5,45){\makebox(0,0)[c]{{\footnotesize $(s,0)$}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(60,63)(133,63)}%
{\color{deep}\put(248,63){\circle*{6.6}}}%
{\color{deep}\put(289,63){\circle*{6.6}}}%
{\color{deep}\put(342,63){\circle*{6.6}}}%
{\color{deep}\put(416,63){\circle*{6.6}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(241,48)(424,48)}%
{\color{ruleline}\linethickness{0.6pt}\Line(241,48)(241,52)}%
{\color{ruleline}\linethickness{0.6pt}\Line(424,48)(424,52)}%
\put(332,38){\makebox(0,0)[c]{{\footnotesize four fields, one common time}}}%
\put(2,24){\makebox(0,0)[l]{{\footnotesize Count fields at each insertion: $p,p'<q$.}}}%
\put(2,10){\makebox(0,0)[l]{{\footnotesize Symmetric thermal and ground states.}}}%
\put(234,24){\makebox(0,0)[l]{{\footnotesize Count all fields in the word: $d<2q$.}}}%
\put(234,10){\makebox(0,0)[l]{{\footnotesize Constrained ground states only.}}}%
\end{picture}\endgroup%
\caption{Two probe geometries, drawn schematically for \(q=3\). Each dot is an elementary field. In A, the example uses one pair per insertion, and the time and site separation are unrestricted. Equality persists under the paired symmetry-preserving perturbations specified below. In B, an example with four fields on different sites illustrates a total-degree bound; their positions are unrestricted but the ground states must remain in the empty/full subspace. No equality for arbitrary distributed two-time vertices is claimed.}\label{fig:geometry}
\end{figure}

The construction uses known ideas. Wang placed odd bound states of fermions in topological bands \cite{cluston}. Wang, Zhou, Yang and Gao considered chiral charge-six superconductivity in doped \(\SU(3)\) spin liquids \cite{charge6}. Our Hamiltonians explicitly supply the higher-charge source rather than explaining its formation. The paired free composite has the standard Majorana chirality of a spinless weak-pairing phase \cite{readgreen}. Pangburn and Gingras give interacting chains in which a single-particle Green-function invariant misses a change in many-body topology \cite{pangburn}. Matching one invariant is weaker than matching whole spectral measures; matching even the electron measures does not fix a pair susceptibility. For static probes, Ocko et al.\ exhibit degenerate states of one Hamiltonian indistinguishable by all two-body operators \cite{ocko}. Here the two ground states belong to different Hamiltonians with opposite thermal chirality. Low-degree words need not act as scalars on the code: their diagonal expectations agree because the states are conjugate.

We first exhibit an explicit Hamiltonian and compare it with a quadratic reference on the same Hilbert space. We then prove equality of two ordered spectral measures rather than appealing to analytic continuation of one response. The static selection rule and its saturating bond are proved last.

\section{A square-lattice realization}\label{sec:model}
Use periodic square tori for the proofs and paired limits of these tori for bulk statements. A finite numerical check below uses real antiperiodic boundary signs instead. There are \(q\) canonical fermions \(c_{r,a}\) at each site, \(q\geq3\) odd, in an ordered occupation basis. Define
\[
 N_r=\sum_{a=1}^q c_{r,a}^{\dagger}c_{r,a},\quad
 P_{r,j}=\id_{\{N_r=j\}},\quad
 A_r=P_{r,0}+P_{r,q},\quad D_r=1-A_r,\quad D=\sum_rD_r .
\]
Let \(f_r=c_{r,q}\cdots c_{r,1}\). With
\(\lvert F\rangle=c_{r,1}^{\dagger}\cdots c_{r,q}^{\dagger}\lvert0\rangle\)
one has \(f_r\lvert F\rangle=\lvert0\rangle\),
\(f_r^\dagger f_r=P_{r,q}\), and \(\{f_r,f_r^\dagger\}=A_r\).
An \(f_r\) or its adjoint vanishes on a partially filled site. At different sites the composites anticommute because \(q\) is odd. Thus on
\(P=\prod_r A_r\) they act as canonical spinless fermions without changing the global parity convention. The two code states at a site are \(\SU(q)\) singlets.

With \(t=\Delta=1,\ \mu=-2,\ \Delta_x=1,\ \Delta_y=i\chi,\ \chi=\pm1\), set
\begin{align}
 K_\chi(f)={}&-\mu\sum_r f_r^\dagger f_r+
 \sum_{r,\delta=x,y}\big[-t f_r^\dagger f_{r+\delta}
 +\Delta_\delta f_r^\dagger f_{r+\delta}^{\dagger}+\hc\big],\\
 H_\chi={}&K_\chi(f)+\sum_r\sum_{j=1}^{q-1} U_jP_{r,j}+V_\epsilon .
 \label{eq:H}
\end{align}
Fix the penalties independently of volume: \(U_1=20,\ U_{q-1}=100\), and \(U_j\geq20\) otherwise, in units of \(t\).
The charge of \(f^\dagger\) in elementary charge units is \(q\). Its pairing term thus fixes a charge-\(2q\) source phase. Only parity, not continuous charge conservation, is required.

For concreteness, allow microscopic hopping conditional on there being exactly one partially filled endpoint both before and after a hop. Write
\begin{align}
 S_{rs}&=D_r A_s+A_r D_s,\notag\\
 V_\epsilon&=-\sum_{rs}\epsilon_{rs} S_{rs}
 \sum_a(c_{r,a}^\dagger c_{s,a}+c_{s,a}^\dagger c_{r,a})S_{rs}.
 \label{eq:mob}
\end{align}
The undirected bonds \(rs\) are the nearest neighbors with real amplitude \(\epsilon\), and optionally the \(x+y\) diagonals with amplitude \(\epsilon/3\). Each bond is counted once. This hopping annihilates \(P\), but it can transport an elementary defect. An ordinary unprojected real hopping will enter separately as a small perturbation.

Complex conjugation \(\mathsf K\) of the ordered real occupation basis fixes each \(c_{r,a}\) and sends \(H_\chi\) to \(H_{-\chi}\). Global \(\SU(q)\) rotates all flavors simultaneously. The determinant representation on \(f_r\) is trivial. Compensated inversion is the unitary transformation
\begin{equation}
 \mathcal I c_{r,a}\mathcal I^{-1}
 = e^{i\pi/(2q)} c_{-r,a}.                         \label{eq:inv}
\end{equation}
It sends \(f_r\) to \(if_{-r}\). On an oriented pair bond the factor from two composites cancels the sign from reversing their order. Thus each \(H_\chi\) separately respects \(\mathcal I\), as well as translations and parity. Inversion alone need not be a symmetry.

\subsection{The encoded band and the full microscopic gap}
In \(P\) the field \(f\) has Bloch Bogoliubov--de Gennes matrix
\[
 h_\chi(k)=\begin{pmatrix}\xi(k)&d_\chi(k)\\
 \overline{d_\chi(k)}&-\xi(k)\end{pmatrix},\qquad
 \begin{aligned}
 \xi(k)&=2-2\cos k_x-2\cos k_y,\\
 d_\chi(k)&=2i\sin k_x-2\chi\sin k_y .
 \end{aligned}
\]
Squaring gives \(E(k)^2=4+8(1-\cos k_x)(1-\cos k_y)\geq4\).
For the orientation \(dk_x\wedge dk_y\) use the lower-band convention in which a massive two-component Dirac point contributes minus one half the product of its orientation and mass signs. At \((0,0),(\pi,0),(0,\pi),(\pi,\pi)\), the mass signs are \((-,+,+,+)\), and the Jacobian signs of \((\Re d_\chi,-\Im d_\chi)\) are \((-\chi,\chi,\chi,-\chi)\). The signed half-sum gives \(C_\chi=-\chi\) for the negative-energy band. Equivalently this counts the signed preimages of a pole of the normalized Bloch vector. The corresponding chiral central charge is \(c_-(\chi)=C_\chi/2\), with one chiral Majorana branch \cite{readgreen}. Reversing the convention reverses both signs, not their opposition. We use the invertible, ungauged fermionic phase. No microscopic transport simulation is needed for this identification.

It remains to check that the encoded band describes the ground phase of the \emph{whole} system. A local change of coordinates gives a useful stronger comparison.

\begin{lemma}\label{lem:domin}
For each fixed odd \(q\) there is a parity-preserving on-site change of basis to one canonical mode \(b_r\) and \(q-1\) canonical auxiliary coordinates \(a_{r,j}\) on the same on-site Hilbert space. With
\(N_{\mathrm{aux}}=\sum_{r,j}a^\dagger_{r,j}a_{r,j}\) and
\(\alpha=20-10-(14q/3)|\epsilon|\), the inequality
\begin{equation}
 H_\chi \ \geq\ K_\chi(b)+\alpha D
 \ \geq\ Q_\chi:=K_\chi(b)+\frac{\alpha}{q-1}N_{\mathrm{aux}}
 \label{eq:domin}
\end{equation}
holds whenever \(\alpha>0\). Both \(H_\chi\) and \(Q_\chi\) have the same unique ground state and energy. Their full-space gaps are at least
\(g=\min\{2,\alpha/(q-1)\}\).
\end{lemma}
\begin{proof}
Map the auxiliary vacuum with \(b\) empty or filled onto the physical \(\lvert0\rangle\) or \(\lvert F\rangle\). These two states have opposite parities, just as their images do. The unused bases have equal dimensions in each parity sector on the two sides and can be bijected within those sectors. The transformation therefore extends to an even local unitary. In decoded coordinates \(A_r\) is the auxiliary-vacuum projector and \(f_r=b_r A_r\) on the full space: both sides kill every auxiliary-occupied state and have the same normalized code matrix element. In particular \(A_r\) commutes with all logical \(b\)'s, and \((q-1)D\geq N_{\mathrm{aux}}\). The transformation need not intertwine \(\SU(q)\). No physical spectator has been introduced.

For a nearest-neighbor logical bond \(h_{rs}\), the corresponding encoded term is \(A_rA_s h_{rs}\). The norm of each hopping or pairing quadrature with unit amplitude is at most one, so \(\|h_{rs}\|\leq 2\). The difference is bounded below by \(-\|h_{rs}\|(D_r+D_s)\). The on-site difference costs at most \(|\mu|D_r\). Summing the four incident bonds gives \(K_\chi(f)-K_\chi(b)\geq-10D\). On a microscopic bond the unprojected sum over flavors has norm at most \(q\). Its compression by \(S_{rs}\) therefore costs at most \(q|\epsilon_{rs}|S_{rs}\leq q|\epsilon_{rs}|(D_r+D_s)\). The four nearest and two diagonal neighbors give \(q(4+2/3)|\epsilon|D\). Together with the penalty this proves \eqref{eq:domin}.

The ground state of the positive-energy auxiliary coordinates is their vacuum. The logical quadratic band is gapped, hence has a unique quasiparticle vacuum on the fixed torus. Their product lies in \(P\), where \(H_\chi=K_\chi(b)=Q_\chi\). The variational principle and \eqref{eq:domin} now give the asserted equality of ground energies and the same spectral-gap lower bound on the orthogonal complement. Moreover the straight interpolation from \(Q_\chi\) to \(H_\chi\) has this ground state and gap. It follows that the full physical Hamiltonian has the invertible chirality of the logical band.
\end{proof}

For example, \(\epsilon=0.36/q\) gives \(\alpha=8.32\), independently of the number of sites; the positive gap bound is for \emph{fixed} \(q\). For \(q=3\) the auxiliary one-particle energy in \(Q_\chi\) is \(4.16\), above the logical gap.

\subsection{What persists under bare hopping?}
\begin{proposition}\label{prop:open}
For fixed \(q\) and local couplings with \(\alpha>0\), the pair \eqref{eq:H} belongs to a volume-independent gapped neighborhood for sufficiently small even local perturbations of fixed range, measured in uniform local strength. In the subfamily preserving the named unitary symmetries and \(V_-=\mathsf K V_+\mathsf K^{-1}\), the perturbed Hamiltonians still have opposite chiral central charges. Real translation- and inversion-invariant flavor-scalar unprojected hopping is allowed. No perturbation radius is asserted.
\end{proposition}
\begin{proof}
We use the product-vacuum comparison of Hastings \cite[Secs.~III--IV, Lemma~1 and Theorem~4]{hastings}. The free-fermion stability conclusion alone would not apply directly since \(H_\chi-Q_\chi\) need not be small. For \(H=H_\chi,\ Q=Q_\chi\), cancel the topology of the reference in the proof by adding a decoupled copy with Hamiltonian \(-Q_{\mathrm{copy}}\). Subtracting the two ground energies \(E_0,E_{\mathrm{inv}}\), the doubled operators obey
\[
 T=(H-E_0)+(-Q_{\mathrm{copy}}-E_{\mathrm{inv}})
 \ \geq\ R=(Q-E_0)+(-Q_{\mathrm{copy}}-E_{\mathrm{inv}}).
\]
They have the same rank-one kernel. Since \(Q\) is a finite-range uniformly gapped quadratic Hamiltonian, the inverse-copy Majorana transformation of \cite[Sec.~III]{hastings} takes \(R\) to a positive number-conserving quadratic Hamiltonian \(\sum_{ij}\psi_i^\dagger B_{ij}\psi_j\), with \(B\geq g\id\). The transformation is exponentially local, with constants uniform in volume. Apply the \emph{same} transformation to \(T\). Its image annihilates the product vacuum and dominates \(g\sum_i n_{\psi_i}\).

A perturbation of fixed range \(R_0\) is measured by \(\sup_r\sum_{X\ni r}\|V_X\|\) in an even local decomposition. In the cube decomposition used in \cite{hastings}, its transformed interaction has an exponential diameter bound of strength \(O(\sup_r\sum_{X\ni r}\|V_X\|)\), at a fixed, possibly smaller exponent, by Lemma~1 there. The same locality assertion applies to the unperturbed \(T\) with fixed finite strength, including its constant energy shift distributed among sites. The constants may depend on \(R_0,q,\alpha\) and the fixed local couplings, including \(\max_j U_j\), but not on volume. At each doubled site \(r\), put \(P_r^{\rm exc}=1-|0_r\rangle\langle0_r|\); then \(\sum_i n_{\psi_i}\geq\sum_r P_r^{\rm exc}\). These commuting on-site projectors have a unique product vacuum. Imposing the vacuum conditions on a region gives exactly the same reduced support in its interior as the global vacuum, as required by the local consistency condition of Theorem~4. After dividing by \(g\), the transformed \(T\) dominates this projector sum and kills its kernel. Apply that theorem to the transformed interacting Hamiltonian and perturbation. This gives a uniform gap along the straight perturbation path. Before the transformation, the two copies are decoupled: the doubled gap is the smaller of the physical and inverse-copy gaps. Thus the physical path itself stays gapped and preserves the chiral central charge.
\end{proof}

\section{Two ordered spectra for every proper on-site cluster}
For a strictly increasing flavor tuple \(A=(a_1,\ldots,a_p)\), \(1\leq p<q\), put
\begin{equation}
 C_{r,A}=c_{r,a_p}\cdots c_{r,a_1},\qquad
 C_{k,A}=|\Lambda|^{-1/2}\sum_{r\in\Lambda} e^{-ik\cdot r} C_{r,A}.
 \label{eq:probe}
\end{equation}
Both \(\{C_{k,A}\}_A\) and their adjoints, for all momenta, belong to the probe space. We call them \emph{proper} because the full \(p=q\) composite is excluded. In a finite-volume thermal state \(\rho_\beta\) define the first ordered normal spectral measure by
\begin{align}
 M_{AB}(k,J)
 &=\sum_{m,n}\rho_m\,\id_{J}(E_n-E_m)
 \langle m|C_{k,A}|n\rangle
 \overline{\langle m|C_{k,B}|n\rangle}.
 \label{eq:leh}
\end{align}
Here \(A,B\) are flavor tuples and \(J\) is a Borel set of energy transfers. With \(\hbar=1\), the sign convention is
\[
 \avg{C_{k,A}(t)C_{k,B}^\dagger(0)}
       =\int_{\mathbb R}e^{-i\omega t}M_{AB}(k,d\omega).
\]
For the second ordered normal measure replace \(C_{k,A}\) and \(C_{k,B}\) in \eqref{eq:leh} by their adjoints. Thus its time correlation has a creator at time \(t\) and an annihilator at zero. Translation invariance makes each normal kernel momentum diagonal. Fourier inversion recovers both orderings for any two sites; stationarity fixes their dependence on the time difference. Define anomalous measures the same way using two annihilators or two creators with momenta adding to zero. This formulation treats bosonic even-\(p\) commutators and fermionic odd-\(p\) anticommutators without confusing their signs.

\begin{theorem}[Proper-cluster spectra]\label{thm:cluster}
For \(\alpha>0\), consider the pair \eqref{eq:H}, or a sufficiently small conjugately paired perturbation in the symmetry class of Proposition~\ref{prop:open}. The complete normal and anomalous two-time proper-cluster data agree in the same physical flavor basis, at the same momentum and frequency. This holds for every \(\beta\geq0\) in finite-volume Gibbs states and in the unique ground states. It holds for paired bulk limits of these states. Each normal order-\(p\) spectral block is a scalar multiple of the identity, the normal cross-order blocks vanish, and every anomalous block vanishes.
\end{theorem}
\begin{proof}
For fixed \(p\), flavor acts on the ordered components as
\(\bigwedge^p\mathbb C^q\) or its complex conjugate, depending on the convention for the physical annihilators. With the same convention for all \(p\), these are irreducible and pairwise inequivalent. One can see inequivalence directly from the central element \(e^{2\pi i/q}\id\), whose characters are distinct for the \(q-1\) allowed values of \(p\). Irreducibility is the standard exterior-power representation of \(\SU(q)\) (the diagonal torus separates the subset weights and flavor permutations act transitively on them). Both the thermal density matrix and every spectral projector of \(H\) are invariant. Consequently the normal kernel on any fixed Borel set intertwines the representation on its two flavor index spaces. Schur's lemma kills the cross-order blocks and makes each diagonal-order block scalar. The scalar is real and nonnegative since the matrix of weights in \eqref{eq:leh} is positive. The identical reasoning works for the second ordered normal kernel.

For an anomalous measure the central phase is that of \(p+p'\) annihilators or \(p+p'\) creators. In the indicated range the only possible positive multiple of \(q\) is \(p+p'=q\). This remaining case has odd total parity since \(q\) is odd. Parity commutes with the Hamiltonian, spectral projectors and state, so that measure vanishes as well. Thus possible duality of the \(p\) and \(q-p\) representations does not produce an extra paired channel.

Let \(m_{\chi,p}^{(1)}(k,\cdot)\) and \(m_{\chi,p}^{(2)}(k,\cdot)\) denote the normal scalar measures. Under \eqref{eq:inv} each on-site component picks up the phase \(e^{ip\pi/(2q)}\) and momentum reverses. The phase cancels in both normal products. It follows that \(m_{\chi,p}^{(j)}(k,\cdot)=m_{\chi,p}^{(j)}(-k,\cdot)\) for \(j=1,2\). Independently, \(\mathsf K\) maps an energy eigenbasis for \(H_+\) to one for \(H_-\), preserving energies and Gibbs weights. All matrix elements of the local operator in the occupation basis are real before Fourier transformation. Thus complex conjugation sends \(C_{k,A}\) to \(C_{-k,A}\), conjugates each spectral weight, and \emph{preserves} the real energy difference in \eqref{eq:leh}. It transposes a normal Hermitian weight matrix, an operation trivial on its real scalar block. Combining the two relations gives
\[
 m_{-,p}^{(j)}(k,J)=m_{+,p}^{(j)}(-k,J)=m_{+,p}^{(j)}(k,J).
\]
No conjugation of a resolvent argument is required. Uniqueness of the finite-volume ground state gives the same argument for the ground projector. For corresponding thermodynamic limits, equality follows first for the time correlation functions of translated local probes and hence for their Fourier distributions. This comparison does not independently select symmetry-broken infinite-volume states on the two sides.
\end{proof}

Equality of the two ordered measures fixes the retarded distributions, complex-frequency transforms off the support, and imaginary-time functions including the appropriate thermal boundary sign. In particular a pair susceptibility is not inferred from a product of matching electron propagators; no factorization is assumed. It is itself one of the normal or anomalous blocks of the theorem. At \(q=3\) one obtains both \(p=1\) and \(p=2\) with all flavor cross terms. For any proposed finite maximum cluster order \(r\), one may choose a fixed odd \(q>r\) with \(q\geq3\). The microscopic dimension and the maximum allowed interaction degree then grow with \(q\).

The proof used the gap only to identify a pair of ground \emph{phases} of opposite chirality in the perturbed family. The flavor, parity, inversion and conjugation steps for Gibbs data do not require a finite-temperature phase diagram. The theorem does not address mixed local monomials such as \(c^\dagger_a c_b\), arbitrary multipoint response at independently selected times, or insertion products over extended clusters. Such operator spaces can have repeated flavor representations and different inversion action. The linear space in \eqref{eq:probe} is not an algebra. Edge measurements also need not preserve compensated inversion.

\section{A sharp equal-time threshold at the constrained point}
In this section there is no unprojected hopping or other perturbation outside \eqref{eq:H}. The conditional hopping in \eqref{eq:mob} may be nonzero. By Lemma~\ref{lem:domin} the ground state lies in \(P\), and its logical component is the quadratic ground state. An elementary monomial is a word in the \(c_{r,a},c^\dagger_{r,a}\). Its degree is the number of letters, irrespective of their positions. Degree at most \(d\) means a linear combination of words of length at most \(d\), so a CAR simplification can only lower the degree.

\begin{theorem}[Static degree threshold]\label{thm:static}
For \(\alpha>0\), the two constrained ground states give the same expectation for every equal-time polynomial of total elementary degree \(d<2q\), including polynomials with spatially distributed fields. In the two-dimensional bulk the bound is attained. With the \(x\)-bond source real and positive, the Hermitian \(y\)-bond observable
\begin{equation}
 W_y(r)=i\big[f_r^\dagger f_{r+y}^\dagger-f_{r+y} f_r\big]
 \label{eq:W}
\end{equation}
has total elementary degree \(2q\) and expectation of sign \(-\chi\).
\end{theorem}
\begin{proof}
Choose a real occupation basis and a common global ordering for the monomials. Odd words have zero expectation by parity, even when the ground state has odd parity. Consider a word \(O\) of even degree \(d<2q\). If \(\langle\eta'|POP|\eta\rangle\ne0\), where both basis states are empty or full at every site, changing the encoded bit at any site requires net occupation change \(q\) or \(-q\) and hence at least \(q\) letters there. Because \(q\) is odd, the parity difference between two code configurations is the parity of the number of flipped sites. An even word therefore flips an even number. Any nonzero number of flips would therefore cost at least \(2q\) letters. Thus \(POP\) is diagonal. The conjugate pair of ground states has equal occupation probabilities in this common basis. The expectation of the same diagonal operator is the same in both, also for complex coefficients. Linearity proves the lower bound for all polynomials. No bound on diameter, number of bonds between fields, or number of distinct sites has been used.

\begin{figure}[htbp]
\centering
\begingroup\sffamily\setlength{\unitlength}{1pt}%
\begin{picture}(448,87)%
\put(3,79){\makebox(0,0)[l]{{\color{deep}\bfseries\footnotesize One encoded bond at $q=3$}}}%
\put(3,61){\makebox(0,0)[l]{{\footnotesize Pair creation}}}%
\put(3,47){\makebox(0,0)[l]{{\footnotesize $f_r^\dagger f_{r+y}^\dagger$}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(113,38)(168,38)}%
{\color{ruleline}\linethickness{0.6pt}\Line(168,38)(168,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(168,62)(113,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(113,62)(113,38)}%
{\color{deep}\put(125,50){\circle{6.2}}}%
{\color{deep}\put(140.5,50){\circle{6.2}}}%
{\color{deep}\put(156,50){\circle{6.2}}}%
\put(140.5,27){\makebox(0,0)[c]{{\footnotesize $r$}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(174,38)(229,38)}%
{\color{ruleline}\linethickness{0.6pt}\Line(229,38)(229,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(229,62)(174,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(174,62)(174,38)}%
{\color{deep}\put(186,50){\circle{6.2}}}%
{\color{deep}\put(201.5,50){\circle{6.2}}}%
{\color{deep}\put(217,50){\circle{6.2}}}%
\put(201.5,27){\makebox(0,0)[c]{{\footnotesize $r+y$}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(305,38)(360,38)}%
{\color{ruleline}\linethickness{0.6pt}\Line(360,38)(360,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(360,62)(305,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(305,62)(305,38)}%
{\color{deep}\put(317,50){\circle*{6.2}}}%
{\color{deep}\put(332.5,50){\circle*{6.2}}}%
{\color{deep}\put(348,50){\circle*{6.2}}}%
\put(332.5,27){\makebox(0,0)[c]{{\footnotesize $r$}}}%
{\color{ruleline}\linethickness{0.6pt}\Line(366,38)(421,38)}%
{\color{ruleline}\linethickness{0.6pt}\Line(421,38)(421,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(421,62)(366,62)}%
{\color{ruleline}\linethickness{0.6pt}\Line(366,62)(366,38)}%
{\color{deep}\put(378,50){\circle*{6.2}}}%
{\color{deep}\put(393.5,50){\circle*{6.2}}}%
{\color{deep}\put(409,50){\circle*{6.2}}}%
\put(393.5,27){\makebox(0,0)[c]{{\footnotesize $r+y$}}}%
{\color{deep}\linethickness{0.9pt}\Line(239,50)(289,50)}%
{\color{deep}\linethickness{0.9pt}\Line(289,50)(284,53)}%
{\color{deep}\linethickness{0.9pt}\Line(289,50)(284,47)}%
\put(267,64){\makebox(0,0)[c]{{\footnotesize $3+3$ fields}}}%
\put(3,7){\makebox(0,0)[l]{{\footnotesize The adjoint reverses both flips; their imaginary quadrature separates the twins at fixed source phase.}}}%
\end{picture}\endgroup%
\caption{The first parity-even off-diagonal contribution to the constrained ground-state expectation. Boxes denote sites; circles denote empty or occupied flavors. At degree \(q\) a single flip is possible, but its expectation vanishes by parity. Pair creation at degree \(2q\) connects two code configurations of the same parity. The drawing depicts a matrix element, not a product-state ansatz for the bulk ground state.}\label{fig:bond}
\end{figure}

Figure~\ref{fig:bond} shows how a bond can reach degree \(2q\). To see that the lower bound cannot be improved, temporarily replace \(\Delta_y=i\chi\) by \(i\eta\), with \(\eta\) real near \(\chi\). In the encoded block the positive dispersion is
\[
 E_\eta(k)=\sqrt{\xi(k)^2+4\sin^2 k_x+4\eta^2\sin^2 k_y}.
\]
The bond average of \eqref{eq:W} is \(|\Lambda|^{-1}\partial_\eta K(f)\), since \(\eta\) appears nowhere else. It is enough to work entirely within \(P\) for this expectation. The logical ground energy density is \(\tfrac12|\Lambda|^{-1}\sum_k(\xi(k)-E_\eta(k))\), including the Nambu factor \(1/2\). Its derivative gives the per-bond ground expectation by translation invariance and Hellmann--Feynman. Near \(\eta=\pm1\) the spectrum remains bounded away from zero, so taking the bulk limit gives
\begin{equation}
 \avg{W_y(r)}_\chi
 =-2\chi\int_{[-\pi,\pi]^2}
       \frac{\sin^2 k_y}{E(k)}\,\frac{d^2 k}{(2\pi)^2}.
 \label{eq:integral}
\end{equation}
The integral is strictly positive: \(E(k)>0\) everywhere and \(\sin^2 k_y>0\) on an open set. The sign changes with \(\chi\). Each term in \eqref{eq:W} is a word of length \(2q\) on two sites, so equality below \(2q\) and distinguishability at \(2q\) give the exact threshold.
\end{proof}

For \(q=3\), any equal-time four-field product, even one with four distinct sites, is therefore blind. All equal-time occupation snapshots also have the same probabilities since the states are conjugate. It is the off-diagonal logical pairing quadrature in \eqref{eq:W}, not a change in the occupation distribution, which first distinguishes the signs. Equation~\eqref{eq:integral} compares the \emph{same} observable at the same bond orientation with a fixed physical source phase. It is not an intrinsic gauge-free probe of an isolated charge-conserving system. Breaking the empty/full constraint with bare hopping removes the argument that \(POP\) controls the expectation. Theorem~\ref{thm:cluster} still applies there in its symmetry class, but Theorem~\ref{thm:static} does not assert the same static threshold.

\section{Finite checks and a broken-symmetry control}
For \(q=3\) we tested the pair response on an antiperiodic \(3\times2\) torus (18 modes). On the lifted lattice \eqref{eq:inv} applies directly. In stored coordinates \(0\leq x<L_x,\ 0\leq y<L_y\), negation contributes an extra sign \((-1)^{[x\ne0]+[y\ne0]}\) per elementary field, which cancels within each on-site pair. We used the lowest state in the even, equal-flavor sector (dimension \(6752\)), not an all-sector search. Adding or removing a pair of flavors \(1,2\) at each site gives sectors of dimension \(6576\) each. Each test includes real \(x+y\) diagonal hopping; the bare test replaces the projected hopping at the same amplitude. At each complex \(z\) we compared the six-by-six responses of conjugate Hamiltonians and sources. The even-cluster commutator takes the addition response from \((z+E_0-H_{\rm add})^{-1}\) minus the removal response from \((z-E_0+H_{\rm rem})^{-1}\), with removal indices transposed.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
Hopping & Twin difference & Solve residual & Off-site response\\
\midrule
Projected, \(0.12\) & \(3.54\times10^{-18}\) & \(7.73\times10^{-12}\) & \(2.21\times10^{-5}\)\\
Bare, \(0.12\) & \(1.10\times10^{-17}\) & \(1.74\times10^{-11}\) & \(3.16\times10^{-5}\)\\
Projected \(+\) directed & \(3.32\times10^{-5}\) & \(4.38\times10^{-12}\) & \(2.76\times10^{-5}\)\\
\bottomrule
\end{tabular}
\caption{Microscopic pair susceptibility at \(z=0.7i\). Twin difference and off-site response are maximum absolute entries, with the latter taken in one twin. The residual is the largest Euclidean norm of a linear-system residual. The third row adds directed imaginary \(x\)-hopping of magnitude \(0.09\), compressed by the same bond projectors as the real hopping.}\label{tab:control}
\end{table}

Table~\ref{tab:control} shows a nonzero off-site response even with projected hopping. The directed term preserves conjugate pairing but breaks compensated inversion, producing a mismatch well above the residual. At \(z=21+2i\) and \(-101+3i\), both symmetric cases give discrepancies below \(2.2\times10^{-17}\) and solve residuals below \(1.8\times10^{-11}\) (Figure~\ref{fig:control}). Sub-residual digits are not certified. The bare amplitude \(0.12\) is a finite-size test, not a radius for Proposition~\ref{prop:open}.

\begin{figure}[htbp]
\centering
\begingroup\sffamily\setlength{\unitlength}{1pt}%
\begin{picture}(448,144)%
\put(1,134){\makebox(0,0)[l]{{\color{deep}\bfseries\footnotesize Comparison at three complex frequencies}}}%
\put(1,117){\makebox(0,0)[l]{{\footnotesize $z$}}}%
{\color{ruleline}\linethickness{0.35pt}\Line(94,22)(94,108)}%
\put(94,14){\makebox(0,0)[c]{{\footnotesize $10^{-18}$}}}%
{\color{ruleline}\linethickness{0.35pt}\Line(164.929,22)(164.929,108)}%
\put(164.929,14){\makebox(0,0)[c]{{\footnotesize $10^{-15}$}}}%
{\color{ruleline}\linethickness{0.35pt}\Line(235.857,22)(235.857,108)}%
\put(235.857,14){\makebox(0,0)[c]{{\footnotesize $10^{-12}$}}}%
{\color{ruleline}\linethickness{0.35pt}\Line(306.786,22)(306.786,108)}%
\put(306.786,14){\makebox(0,0)[c]{{\footnotesize $10^{-9}$}}}%
{\color{ruleline}\linethickness{0.35pt}\Line(377.714,22)(377.714,108)}%
\put(377.714,14){\makebox(0,0)[c]{{\footnotesize $10^{-6}$}}}%
{\color{ruleline}\linethickness{0.35pt}\Line(425,22)(425,108)}%
\put(425,14){\makebox(0,0)[c]{{\footnotesize $10^{-4}$}}}%
\put(2,95){\makebox(0,0)[l]{{\footnotesize $0.7i$}}}%
{\color{ruleline}\linethickness{0.28pt}\Line(90,95)(426,95)}%
{\color{deep}\put(106.981,100){\circle*{5.3}}}%
{\color{ink}\linethickness{0.7pt}\Line(254.959,98.1)(258.759,101.9)}%
{\color{ink}\linethickness{0.7pt}\Line(254.959,101.9)(258.759,98.1)}%
{\color{ink}\linethickness{0.6pt}\Line(116.395,92.8)(120.795,92.8)}%
{\color{ink}\linethickness{0.6pt}\Line(120.795,92.8)(120.795,97.2)}%
{\color{ink}\linethickness{0.6pt}\Line(120.795,97.2)(116.395,97.2)}%
{\color{ink}\linethickness{0.6pt}\Line(116.395,97.2)(116.395,92.8)}%
{\color{ink}\linethickness{0.7pt}\Line(263.301,93.1)(267.101,96.9)}%
{\color{ink}\linethickness{0.7pt}\Line(263.301,96.9)(267.101,93.1)}%
{\color{warm}\linethickness{1pt}\Line(410.684,88)(416.684,88)}%
{\color{warm}\linethickness{1pt}\Line(416.684,88)(413.684,93)}%
{\color{warm}\linethickness{1pt}\Line(413.684,93)(410.684,88)}%
{\color{ink}\linethickness{0.7pt}\Line(249.119,88.1)(252.919,91.9)}%
{\color{ink}\linethickness{0.7pt}\Line(249.119,91.9)(252.919,88.1)}%
\put(2,68){\makebox(0,0)[l]{{\footnotesize $21+2i$}}}%
{\color{ruleline}\linethickness{0.28pt}\Line(90,68)(426,68)}%
{\color{deep}\put(107.732,73){\circle*{5.3}}}%
{\color{ink}\linethickness{0.7pt}\Line(260.703,71.1)(264.503,74.9)}%
{\color{ink}\linethickness{0.7pt}\Line(260.703,74.9)(264.503,71.1)}%
{\color{ink}\linethickness{0.6pt}\Line(123.234,65.8)(127.634,65.8)}%
{\color{ink}\linethickness{0.6pt}\Line(127.634,65.8)(127.634,70.2)}%
{\color{ink}\linethickness{0.6pt}\Line(127.634,70.2)(123.234,70.2)}%
{\color{ink}\linethickness{0.6pt}\Line(123.234,70.2)(123.234,65.8)}%
{\color{ink}\linethickness{0.7pt}\Line(263.072,66.1)(266.872,69.9)}%
{\color{ink}\linethickness{0.7pt}\Line(263.072,69.9)(266.872,66.1)}%
{\color{warm}\linethickness{1pt}\Line(399.269,61)(405.269,61)}%
{\color{warm}\linethickness{1pt}\Line(405.269,61)(402.269,66)}%
{\color{warm}\linethickness{1pt}\Line(402.269,66)(399.269,61)}%
{\color{ink}\linethickness{0.7pt}\Line(262.664,61.1)(266.464,64.9)}%
{\color{ink}\linethickness{0.7pt}\Line(262.664,64.9)(266.464,61.1)}%
\put(2,41){\makebox(0,0)[l]{{\footnotesize $-101+3i$}}}%
{\color{ruleline}\linethickness{0.28pt}\Line(90,41)(426,41)}%
{\color{deep}\put(99.656,46){\circle*{5.3}}}%
{\color{ink}\linethickness{0.7pt}\Line(257.208,44.1)(261.008,47.9)}%
{\color{ink}\linethickness{0.7pt}\Line(257.208,47.9)(261.008,44.1)}%
{\color{ink}\linethickness{0.6pt}\Line(104.861,38.8)(109.261,38.8)}%
{\color{ink}\linethickness{0.6pt}\Line(109.261,38.8)(109.261,43.2)}%
{\color{ink}\linethickness{0.6pt}\Line(109.261,43.2)(104.861,43.2)}%
{\color{ink}\linethickness{0.6pt}\Line(104.861,43.2)(104.861,38.8)}%
{\color{ink}\linethickness{0.7pt}\Line(258.163,39.1)(261.963,42.9)}%
{\color{ink}\linethickness{0.7pt}\Line(258.163,42.9)(261.963,39.1)}%
{\color{warm}\linethickness{1pt}\Line(386.075,34)(392.075,34)}%
{\color{warm}\linethickness{1pt}\Line(392.075,34)(389.075,39)}%
{\color{warm}\linethickness{1pt}\Line(389.075,39)(386.075,34)}%
{\color{ink}\linethickness{0.7pt}\Line(257.424,34.1)(261.224,37.9)}%
{\color{ink}\linethickness{0.7pt}\Line(257.424,37.9)(261.224,34.1)}%
{\color{deep}\put(96,117){\circle*{5.3}}}%
\put(103,117){\makebox(0,0)[l]{{\footnotesize projected}}}%
{\color{ink}\linethickness{0.6pt}\Line(165,115)(169.4,115)}%
{\color{ink}\linethickness{0.6pt}\Line(169.4,115)(169.4,119.4)}%
{\color{ink}\linethickness{0.6pt}\Line(169.4,119.4)(165,119.4)}%
{\color{ink}\linethickness{0.6pt}\Line(165,119.4)(165,115)}%
\put(175,117){\makebox(0,0)[l]{{\footnotesize bare}}}%
{\color{warm}\linethickness{1pt}\Line(212,115)(218,115)}%
{\color{warm}\linethickness{1pt}\Line(218,115)(215,120)}%
{\color{warm}\linethickness{1pt}\Line(215,120)(212,115)}%
\put(223,117){\makebox(0,0)[l]{{\footnotesize projected + directed}}}%
\put(329,117){\makebox(0,0)[l]{{\footnotesize $\times$ solve residual}}}%
\put(259,2){\makebox(0,0)[c]{{\footnotesize Absolute magnitude (log scale)}}}%
\end{picture}\endgroup%
\caption{Pair response on the \(3\times2\) torus. At each \(z\), the three symbols (from top to bottom: projected, bare, and projected plus directed hopping) give the largest absolute entry of the difference between twin responses. A cross on the same row gives the corresponding largest linear-solve residual, not an error bound on that difference. The directed control breaks compensated inversion and separates the twins at all three sampled frequencies.}\label{fig:control}
\end{figure}

\clearpage
For the on-site comparison, direct matrices on two and four open sites at \(q=3\) have exact zero code block in \(H-Q\), of dimensions \(4\) and \(16\). The respective orthogonal-block minima are approximately \(9.54781\) and \(9.41442\) in the examples tested. For the latter the eigenpair residual is below \(8.0\times10^{-10}\). These are checks of the operator bound, not of a bulk gap by finite-size scaling. Separately, for the two-site encoded test states \((|0,0\rangle\pm i|F,F\rangle)/\sqrt2\), enumeration of even Majorana products with strictly increasing indices and degree below \(2q\) found no unequal expectation among \(562\) words at \(q=3\) or \(169766\) at \(q=5\). These test states check the projection algebra, not a two-dimensional phase. Quadratures on \(101^2,301^2,801^2\) momentum grids give \(\avg{W_y}_+\simeq-0.3329818295\). The nonzero sign, unlike the displayed decimal accuracy, is analytic.

\section*{Related work on composite probes}
Several ingredients of this example have precedents. Honerkamp proposed \(p\)-wave pairing of trions on a square lattice, without establishing a chiral combination or comparing the spectra of opposite phases \cite[slides~32--33]{honerkamp}. In the \(\SU(3)\) Anderson impurity model, Moca et al.\ describe the single-fermion, pair and trion multiplets. Their selection rule makes the retarded Green function diagonal in irreducible components and scalar within each multiplet \cite[Eq.~(26) and Table~I]{moca}. That rule accounts for the flavor structure, not the equality of two bulk systems at the same momentum.

He et al.\ found interacting transitions at which a one-particle Green-function invariant remains unchanged \cite{he}. A closer comparison comes from the fractionalized Chern model of Bollmann et al.\ \cite{bollmann}: at its \(J=0\) point conserved star operators forbid off-site electron propagation. Matching one-electron spectra for conjugate Hall bands is a consequence there, not a comparison of mobile proper clusters in an ungauged phase. The honeycomb spin liquid of Kitaev and the dynamical spin response calculated by Knolle et al.\ give another analogue \cite{kitaev,knolle}: the comparison between opposite chiralities concerns lattice-summed single-spin spectra, not all sublattice-resolved matrix elements or elementary fermion clusters.

Kuklov and Moritz distinguished constituent occupation from whole-composite transfer in the projected low-energy space of a Bose--Fermi mixture \cite[Appendix~B]{kuklov}. Yoshida and Katsura obtained exact fixed-number states on an empty/full fermion chain and computed their degree-\(2q\) cluster transfer \cite[Theorem~2]{yoshida}. Opposite rephasings of one site in their states give a static comparison with the same first distinguishing degree. This is a consequence of their construction, not a transition between distinct thermal phases. Here the static bond distinguishes the constrained ground states of the same pair for which the proper-cluster spectra agree.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. GPT-6 Astra and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}